\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Hugejile Liang},pdftitle={Distances shared by many pins in a random square grid}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sset}{\mathcal S}
\newcommand{\D}{\mathcal D}
\newcommand{\Cset}{\mathcal C}
\newcommand{\tail}{\overline\Phi}
\newcommand{\LL}{\log\log N}
\title{Distances shared by many pins in a random square grid}
\author{Hugejile Liang}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $A$ be a random subset of a square grid of $N$ sites. For every nonempty set of pins $X$, we approximate the set of squared distances attained from each pin to $A$. With high probability the error in symmetric difference is $o(N/\sqrt{\log N})$ simultaneously for all $X$, even when the pins are chosen after observing $A$. At a limiting density in $(0,1)$, the fraction of shared distances retained from the full grid follows a Gaussian upper-tail profile as $\log\log |X|$ crosses $\tfrac12(\log 2)\log\log N$. For logarithmically many random pins, almost all shared distances can survive even when no common nonzero translation does.
\end{abstract}

\section{The uniform estimate}
A squared distance belongs to the intersection studied here if every pin has a target at that distance. The targets may differ. For example, two pins forming the entire target set share their mutual distance, although no nonzero translation keeps both in the set.
Write $G=\{0,\ldots,M-1\}^2$, $N=M^2$ and let $M\to\infty$. For a nonempty set $X\subseteq G$ of $r$ pins put
\[
 \D_X(A)=\bigcap_{x\in X}\{\|x-y\|^2:y\in A,\ y\ne x\},\qquad
 h_X=\min_{x\in X}\max_{y\in G}\|x-y\|^2.
\]
We count squared distances, which preserves cardinality. The target $y$ can depend on the pin. We allow $X$ to be chosen after observing $A$, including $X\subseteq A$. Let $\Sset$ be the set of positive sums of two integer squares, $B(u)=|\Sset\cap[1,u]|$, and $R(t)=|\{z\in\Z^2:\|z\|^2=t\}|$. All logarithms are natural. Set
\[
 \mu_N=\tfrac12(\log 2)\LL,\quad
 \sigma_N=(\log 2)\sqrt{(\LL)/2},
\]
\[
 b_N(r,p)=\frac{\log(\log(er)/q)-\mu_N}{\sigma_N},\quad q=-\log(1-p).
\]
Let $\tail$ be the standard normal upper tail. In the Bernoulli model each site is retained independently with probability $p=p_N$. In the fixed-size model $A$ is uniform of size $n$ and $p=n/N$. Throughout $0<p\le 1-\eta$ for a fixed $\eta>0$.

\begin{theorem}\label{main}
In either model, define the deterministic set
\[
 \Cset_X=\{t\in\Sset:t\le h_X,\ qR(t)\ge\log(er)\}.
\]
Then, with $\triangle$ denoting symmetric difference,
\begin{align}
 \max_{\varnothing\ne X\subseteq G}\frac{|\D_X(A)\triangle\Cset_X|}{B(N)}&\xrightarrow{\PP}0,\label{setlaw}\\
 \max_{\varnothing\ne X\subseteq G}
 \left|\frac{|\D_X(A)|}{B(h_X)}-\tail(b_N(|X|,p))\right|&\xrightarrow{\PP}0.\label{law}
\end{align}
\end{theorem}
Here $(M-1)^2/2\le h_X\le 2(M-1)^2$, so the denominators are comparable. When the normal tail tends to zero the estimate is additive. It does not assert that the intersection is empty.

\begin{corollary}\label{full}
Uniformly in nonempty $X\subseteq G$, $|\D_X(G)|=(1+o(1))B(h_X)$. Define the retained fraction $F_X=|\D_X(A)|/|\D_X(G)|$ for all sufficiently large $N$. In the rest of this corollary assume $p_N\to p_0\in(0,1)$ in either model, using $p_N=n/N$ for uniform sampling. For every fixed $C>0$,
\[\max_{1\le |X|\le(\log N)^C}|F_X-1|\xrightarrow{\PP}0.\]
For any sequence $r=r_N$ with $1\le r\le N$, the following limits hold uniformly in probability over $|X|=r$, meaning $\max_{|X|=r}|F_X-f|\xrightarrow{\PP}0$ for the indicated limit $f$. If $\log r=(\log N)^{\alpha+o(1)}$ with $0<\alpha<1$, then $f=1$ for $\alpha<(\log 2)/2$ and $f=0$ for $\alpha>(\log 2)/2$. In the window $\log\log r=\mu_N+z\sigma_N+o(\sigma_N)$ with fixed real $z$, the limit is $f=\tail(z)$.
\end{corollary}
The density assumption matters. If $n=\lfloor N/\log N\rfloor$, then $|\D_X(A)|\le n=o(B(N))$ for every nonempty $X$, even for a single pin. More generally, for $r=1$ and $p_N\sim(\log N)^{-\beta}$, $\beta>0$, Theorem~\ref{main} gives limits $1$, $1/2$ and $0$ for $F_X$ as $\beta$ lies below, at or above $(\log 2)/2$, respectively.

\paragraph{What the cutoff resolves.} Multiplying $\log(er)$ in the definition of $\Cset_X$ by any fixed constant $c>0$ shifts the standardized cutoff by $\log c/\sigma_N=o(1)$. Lemma~\ref{normal} below shows that only $o(B(N))$ values can change membership, uniformly in $X$. Thus \eqref{setlaw} describes the whole set up to a small exceptional fraction. It does not decide membership at each radius or identify a unique multiplicative constant.

\paragraph{Related work.} Guth and Katz \cite{gk} count distances over all pairs in a planar set. Perpendicular bisectors also occur in the study of configurations with few distances by Lund, Sheffer and de Zeeuw \cite{lsz}. Lund and Petridis \cite{lp} study pinned distance bounds over fields and bisector energy in the Euclidean plane. Giannitsi and Palsson \cite{gp} obtain distance patterns in every subset of positive relative density inside a random lattice set in dimensions $d\ge5$. In our planar model the targets are the sampled sites, and the pin set varies over all nonempty subsets of the ambient grid.

Here a bisector bounds the number of radii at which two prescribed pins can use the same target. After removing those radii we estimate an intersection of pinned distance sets and obtain one bound valid for all choices of pins. The angular input comes from Erd\H{o}s and Hall \cite{eh} and can also be obtained from Dias \cite{dias}. The normal approximation belongs to the weighted Erd\H{o}s--Kac framework studied by Fan \cite{fan}. The weight here is $1_{\Sset}$ and the additive function is $\sum_{\ell\mid t,\,\ell\equiv1\pmod4}\log(1+v_\ell(t))$, equal to $\log(R(t)/4)$ on $\Sset$. We include a direct proof to keep track of uniformity in the cutoff.

\section{Arithmetic and the square boundary}
We use the classical two-term estimate for sums of two squares (see \cite[Classical Theorem 1 and Section 1.2.2]{clm}) with Landau--Ramanujan constant $K$,
\begin{equation}\label{landau}
 B(u)=K\frac{u}{\sqrt{\log u}}\left(1+O(1/\log u)\right).
\end{equation}
We give details of the normal approximation to specify the sampling measure. Each represented integer receives weight one.

\begin{lemma}\label{normal}
Uniformly for $N/3\le u\le 2N$ and $a\in\mathbb R$,
\[
 \frac{\#\{t\in\Sset:t\le u,\ \log R(t)\ge\mu_N+a\sigma_N\}}{B(u)}=\tail(a)+o(1).
\]
\end{lemma}
\begin{proof}
Choose $t$ uniformly in $\Sset\cap[1,u]$. Put $L=\log\log u$, $D=\exp(L^{1/4})$, and $y=u^{1/D}$. Use only primes $l\equiv1\pmod4$ in the following sums. Let $W$ count those $l\le y$ dividing $t$. For a product $d$ of at most $k$ distinct such primes, with $k$ fixed, division by $d$ preserves representability on multiples of $d$. Thus
\[
 \PP(d\mid t)=\frac{B(u/d)}{B(u)}=\frac1d(1+O_k(D^{-1})).
\]
Compare $W$ with the sum $W'$ of independent Bernoulli variables of means $1/l$ for the same primes. Expanding the $j$th raw moment and grouping repeated primes gives an error $O_k(D^{-1}(1+L)^j)$ for $j\le k$, since the sum of reciprocal products over tuples with $i$ distinct primes is at most $O_k((\sum_{l\le y}1/l)^i)$. Centering both variables by $m=\E W'$ therefore costs $O_k(D^{-1}(1+L)^k)=o(1)$ in the $k$th moment. Mertens' theorem for progressions gives
\[
 m=\tfrac12 L+O(L^{1/4}+1),\qquad \operatorname{Var}(W')=m+O(1).
\]
For each fixed order $j\ge3$, the cumulant of $W'$ is $O_j(m)$ by summing the Bernoulli cumulants. The normalized moments converge to Gaussian moments, and the moment method gives $(W-L/2)/\sqrt{L/2}\Rightarrow\mathcal N(0,1)$.

The expected contribution of $y<l\le\sqrt u$ to the distinct prime count is $O(\sum_{y<l\le\sqrt u}1/l)=O(1+L^{1/4})$ by \eqref{landau}. At most one larger prime occurs. The expected number of additional prime powers is bounded. Indeed, for $l^a\le\sqrt u$, $a\ge2$, sum $O(l^{-a})$. For larger powers use $B(u/l^a)\le u/l^a$ and
\[
 \sqrt{\log u}\sum_{l^a>\sqrt u,\ a\ge2}l^{-a}
 \le \sqrt{\log u}\,u^{-1/8}\sum_{l,\ a\ge2}l^{-3a/4}=o(1).
\]
Jacobi's formula $R(t)=4\prod_{l\mid t}(1+v_l(t))$ with our prime convention now gives $\log R(t)=(\log 2)W+o_{\PP}(\sqrt L)$ by Markov's inequality. Replacing $u$ by $N$ in the centering and scale changes the standardized variable by $o_{\PP}(1)$ throughout the stated range. Convergence to a continuous distribution is uniform in the cutoff. Applying this along every sequence $u\in[N/3,2N]$ proves the claim.
\end{proof}

\begin{lemma}\label{arc}
Fix $0<\epsilon<1/8$. Outside a set of $o_\epsilon(B(N))$ values $t\in\Sset\cap[1,2N]$, the following holds simultaneously for all $x\in G$. If $t\le\max_{y\in G}\|x-y\|^2-\epsilon N$, then
\[ |S_x(t)|\ge c_\epsilon R(t),\qquad S_x(t)=\{y\in G:\|y-x\|^2=t\}, \]
where $c_\epsilon>0$ depends only on $\epsilon$.
\end{lemma}
\begin{proof}
Reflect the axes about the pin to place a farthest corner at $(u,v)$ relative to it, where $u,v\in[(M-1)/2,M-1]$. Put $D=\sqrt{u^2+v^2}$ and $\rho=\sqrt t$. Then $1-\rho/D\ge\epsilon N/(2D^2)\ge\epsilon/4$. The vector $\rho(u,v)/D$ has slack at least $\epsilon(M-1)/8$ below both upper coordinate bounds. Its angle stays in $[\arctan(1/2),\arctan 2]$. Rotating by at most $\epsilon/100$ radians keeps the coordinates nonnegative and within those bounds, since $\rho\le\sqrt2 M$.

For clarity we give the transfer from the integers in \cite[Theorem 1]{eh} to all represented values. For an arc $I$, count endpoints with half weight and normalize by the number of representations. Call a represented integer bad if for some arc this fraction differs from $|I|/(2\pi)$ by more than $\epsilon/(400\pi)$. Among integers $m$ supported on primes $1\bmod 4$, the number $E(u)$ of bad $m\le u$ is $o(B(u))$ by that theorem, since the total number of such $m$ is at most $B(u)$.

Write $t=bm$ uniquely with $b=2^a d^2$, where every prime factor of $d$ is $3\bmod 4$ and $m$ is as above. Multiplication by $d(1+i)^a$ gives a bijection of Gaussian integers of norm $m$ onto those of norm $t$, by unique factorization. A common rotation preserves the supremum over arcs. For $Y=2N$, the bad count is therefore bounded by $\sum_{b\le Y}E(Y/b)$ over these $b$. For $b\le\sqrt Y$, \eqref{landau} gives $E(Y/b)/B(Y)\ll 1/b$. Each fixed summand tends to zero and $\sum_b b^{-1}<\infty$. For larger $b$,
\[
 \sum_{\sqrt Y<b\le Y}E(Y/b)\le Y\sum_{b>\sqrt Y}b^{-1}
 \le Y^{7/8}\sum_b b^{-3/4}=o(B(Y)),
\]
since $\sum_{a\ge0}2^{-3a/4}\sum_{d\ge1}d^{-3/2}<\infty$. Equivalently, one may apply \cite[Theorem 2]{dias} in $\mathbb Q(i)$, where the Gaussian integers form a principal ideal domain.

The allowed closed arc has length $\epsilon/50$. Its actual count dominates the endpoint-weighted count. Thus we may take $c_\epsilon=3\epsilon/(400\pi)$, with the same exceptional set for every pin.
\end{proof}
The lemma gives the deterministic claim of Corollary~\ref{full}. Indeed all the good $t\le h_X-\epsilon N$ occur, and the strip $(h_X-\epsilon N,h_X]$ contains $O(\epsilon B(N))+o(B(N))$ represented values by \eqref{landau}. Let $N\to\infty$ first and then $\epsilon\downarrow0$.

\section{Proof of the uniform estimate}
First work under independent sampling. Write $w=(\LL)^{1/4}$ and $r_0=\lceil\exp(\sqrt{\log N})\rceil$. Fix $X$ of size $1\le r\le r_0$. We bound the expected size of the symmetric difference in \eqref{setlaw} uniformly over these choices. Only $t\le h_X$ need be considered. Remove the boundary strip and the exceptions of Lemma~\ref{arc}. Also discard the transition interval
\[
 \big|\log R(t)-\log(\log(er)/q)\big|\le w.
\]
The transition interval alone costs $o(B(N))$ uniformly, by Lemma~\ref{normal} and $w/\sigma_N\to0$. For fixed $\epsilon$ the boundary strip costs $O(\epsilon B(N))+o(B(N))$ and the angular exceptions cost $o_\epsilon(B(N))$.

For $qR(t)>e^w\log(er)$ the probability that some pin misses $t$ is at most
\[
 \sum_{x\in X} e^{-q|S_x(t)|}\le r\exp(-c_\epsilon e^w\log(er))=o_\epsilon(1).
\]
For the reverse estimate remove all radii at which two different pins have a common target. For each pair of pins, the targets lie on their perpendicular bisector, which has at most $M$ grid points. This costs at most $M\binom r2=o(B(N))$ squared radii. The remaining sets $S_x(t)$ for a fixed $t$ are disjoint. When $qR(t)<e^{-w}\log(er)$, independence gives
\begin{align*}
 \PP(t\in\D_X(A))&=\prod_{x\in X}(1-e^{-q|S_x(t)|})\\
 &\le \min\{e^{-w}\log(er),\ \exp(-r(er)^{-e^{-w}})\}=o(1).
\end{align*}
Use the first bound for $r\le\exp(e^{w/2})$ and the second otherwise. Summing, taking the limit superior after division by $B(N)$ as $N\to\infty$, and then letting $\epsilon\downarrow0$ yields
\[
 \sup_{1\le|X|\le r_0}\E |\D_X(A)\triangle\Cset_X|=o(B(N)).
\]
Changing a single target's membership can affect at most $r$ squared radii. The bounded differences inequality \cite{mc} applied to the symmetric difference gives, for fixed $a>0$ and all large $N$,
\[
 \PP\!\left(\max_{1\le|X|\le r_0}|\D_X(A)\triangle\Cset_X|>aB(N)\right)
 \le r_0 N^{r_0}\exp\left(-\frac{a^2 B(N)^2}{2Nr_0^2}\right).
\]
The bound is $o(N^{-k})$ for every fixed $k$, as $r_0=N^{o(1)}$. When $p=n/N$, conditioning on $|A|=n$ costs at most a factor $N+1$ since $n$ is a mode of the binomial law. Thus the estimate holds also under uniform fixed-size sampling.

Finally $b_N(r_0,p)\to+\infty$ uniformly because $q\le-\log\eta$ and $1/2>(\log 2)/2$. Lemma~\ref{normal} shows $|\Cset_X|=o(B(N))$ for $|X|=r_0$. Both sets in \eqref{setlaw} shrink when pins are added. For larger $X$ bound their union by the union for any $r_0$-element subset. This proves \eqref{setlaw}. Lemma~\ref{normal} at $u=h_X$ proves \eqref{law}. The remaining claims of Corollary~\ref{full} follow by substitution. \hfill$\square$

\section{When a shared translation is impossible}
Let $T_X(A)=\{v\in\Z^2\setminus\{0\}:X+v\subseteq A\}$. A shared translation realizes a shared distance. Requiring every pin to use the same vector can change the answer substantially.

\begin{corollary}
Fix $0<p<1$ and let $A$ have size $\lfloor pN\rfloor$ uniformly. Choose $X$ uniformly among the $r$-subsets of $A$, where $r=\lceil c\log N\rceil$ and $c>1/\log(1/p)$. With probability tending to one,
\[
 T_X(A)=\varnothing,\qquad |\D_X(A)|=(1/2+o(1))B(N).
\]
\end{corollary}
\begin{proof}
Equivalently choose $X$ uniformly from $G$ and then complete it uniformly to $A$. With probability $1-O(r^4/N)$ the ordered nonzero differences in $X$ are all distinct. Indeed each nontrivial equality of two differences determines one point given the others. On this event each nonzero translate overlaps $X$ in at most one point. If a translate lies in $G$ and needs $k\ge r-1$ new sites, its conditional probability of success is $(n-r)_k/(N-r)_k\le p^{r-1}$, where $n=\lfloor pN\rfloor$ and $(a)_k$ is a falling factorial. Fewer than $4N$ nonzero translations are possible and $Np^{r-1}=o(1)$.

For each fixed $0<\delta<1$, a central square of side $\delta M$ contains at least $\delta^2 N/2$ sites for large $M$. The probability that $X$ misses it is at most $(1-\delta^2/2)^r$. On a hit we have $h_X/N\le (1+\delta)^2/2$. Taking $N\to\infty$ and then $\delta\downarrow0$ gives $h_X/N\to1/2$ in probability by the deterministic lower bound. Apply Corollary~\ref{full} and \eqref{landau}.
\end{proof}

\paragraph{Finite comparison.} We sampled 32 independent uniform subsets of size 32,768 from a $256\times256$ grid. Within each trial we took nested initial segments of a random ordering of the retained sites. Rows are therefore paired across pin counts. The columns headed Lengths, $|\D_X(A)|$ and $|\D_X(G)|$ give means over the same 32 trials. Lengths counts distinct lengths of nonzero common translations. SD is the sample standard deviation of $|\D_X(A)|$. The last column counts trials with no such translation.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
Pins & Lengths & $|\D_X(A)|$ & SD & $|\D_X(G)|$ & No translation\\
\midrule
1 & 11810.3 & 11810.3 & 2537.9 & 13820.3 & 0/32\\
4 & 578.5 & 7019.0 & 814.1 & 9674.1 & 0/32\\
8 & 12.7 & 5391.9 & 479.1 & 8865.7 & 1/32\\
16 & 0.0 & 3902.2 & 344.9 & 7950.7 & 32/32\\
32 & 0.0 & 2769.4 & 198.5 & 7511.3 & 32/32\\
64 & 0.0 & 1887.8 & 140.4 & 7124.7 & 32/32\\
\bottomrule
\end{tabular}
\end{center}
The table illustrates the difference between the two counts at finite size. It cannot estimate the limiting Gaussian profile. To reproduce the samples use Python 3.11.9 and NumPy 2.4.6. Run \texttt{experiment.py} with seed 105 through side lengths 32, 64, 128 and 256 in that order, then \texttt{audit\_counts.py}. The latter reuses the same draws, counts shared distances by separate lists of distinct radii, and exports all 192 observations. The first script also compares exhaustive counts with inclusion--exclusion on a $3\times3$ grid.

\paragraph{Scope.} The result concerns random targets in a square lattice. Arbitrary dense sets can have congruence obstructions. For example, if only points with both coordinates even are kept, squared distances from those pins are multiples of four. The uniform estimate does not give a deterministic lower bound for arbitrary planar sets.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.

\end{document}